\documentclass[11pt]{article}
\usepackage[a4paper,margin=32mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfkeywords={Cantor sets, Minkowski sums, bi-Lipschitz universality},pdfauthor={Obinna Okechukwu},pdftitle={Cantor sums in sets of positive measure}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\osc}{\operatorname{osc}}
\title{Cantor sums in sets of positive measure}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle

\begin{abstract}
In their study of the Erd\H{o}s similarity problem, Feng, Lai and Xiong (2023, published 2024) proved that certain countable sets with infinitely many limit points embed by a bi-Lipschitz map of the line into every measurable set of positive measure.
They asked whether a Cantor set or a sum of three infinite sets can have this property.
We answer both questions affirmatively with maps whose derivatives vary arbitrarily little in relative terms on the whole line.
We prove that every nonempty perfect subset of $\mathbb R$ contains a single Cantor set $C$ such that for every finite sum $S=a_1C+\cdots+a_hC$ with real coefficients, every measurable set $E$ of positive measure and every $0<\varepsilon<1$, there are an increasing $C^1$ diffeomorphism $f$ of $\mathbb R$ and a constant $\lambda>0$ with $f(S)\subset E$, $f'|_S=\lambda$ and $\sup_{\mathbb R}|f'/\lambda-1|<\varepsilon$.
The branches of $C$ split at different scales, so that we can put the sums in order even when several choices of summands give the same point. The results are formalized in Lean.
\end{abstract}

\noindent\textbf{Keywords.} Cantor sets, Minkowski sums, bi-Lipschitz universality.

\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 28A78. Secondary 26A16.

\section{Introduction}

Can every measurable set of positive length contain a bi-Lipschitz copy of the same Cantor set? Feng, Lai and Xiong ask this question and its analogue for the sum of three infinite sets \cite[after Theorem~1.4]{FLX}. In their formulation a set $S\subset\R$ is \emph{bi-Lipschitz measure universal} if for every Lebesgue measurable $E\subset\R$ of positive measure there is a bi-Lipschitz map $f\colon\R\to\R$ with $f(S)\subset E$.

The original question concerns similarities. In 1974 Erd\H{o}s \cite[Problem~4.33.7, p.~204]{Erdos} asked whether for every infinite $A\subset\R$ there is a measurable set of positive measure containing no copy $t+\lambda A$ with $\lambda\ne0$. Svetic \cite{Svetic} surveys the early work on affine copies. Jung, Lai and Mooroogen \cite[\S\S1--3]{JLM} trace the development of the bi-Lipschitz and sumset variants. Feng, Lai and Xiong \cite[\S1.2]{FLX} credit Xiong Jin with suggesting that one allow bi-Lipschitz maps.

Feng, Lai and Xiong \cite[Theorem~1.1]{FLX} prove bi-Lipschitz measure universality for any strictly decreasing positive null sequence $(x_j)$ with $\limsup_j x_{j+N}/x_j<1$ for some $N$. They obtain $f'(0)=1$. When $x_{j+1}/x_j\to1$, they obtain a compact set of positive measure avoiding every bi-Lipschitz copy \cite[Theorem~1.2]{FLX}, extending the affine results of Falconer \cite{Falconer} and Eigen \cite{Eigen}. They also give examples with infinitely many points of accumulation. If $A=\{x_j:j\ge1\}$ is a positive sequence with $x_1+\sum_j x_{j+1}/x_j<1/8$, their result \cite[Theorem~1.4]{FLX} applies to $\bigcup_{j\ge1}3^{-j}(1+A)$.

We prove that a single Cantor set gives affirmative answers to both questions, even under a global bound on the variation of the derivative relative to its value on the source sum. Here a perfect set is closed with no isolated points, and a Cantor set in $\R$ is a nonempty compact perfect set with empty interior. For $a\in\R^h$ we write
\[
 S_a(C)=a_1C+\cdots+a_hC
       =\left\{\sum_{\nu=1}^h a_\nu x_\nu:x_1,\ldots,x_h\in C\right\}.
\]
The variables range independently over $C$. We use $|E|$ for Lebesgue measure.

\begin{theorem}\label{thm:main}
For every nonempty perfect $P\subset\R$ there exists a Cantor set $C\subset P$ such that for every integer $h\ge1$, every $a\in\R^h$, every measurable $E\subset\R$ of positive measure and every $0<\eps<1$, there are $\lambda>0$ and an increasing $C^1$ diffeomorphism $f$ of $\R$ satisfying, for $S=S_a(C)$,
\begin{equation}\label{eq:goal}
 f(S)\subset E,\qquad f'|_S=\lambda,\qquad
 \sup_{x\in\R}\left|\frac{f'(x)}{\lambda}-1\right|<\eps .
\end{equation}
\end{theorem}

All numbered results in this paper have been verified in Lean 4 without additional axioms. The formalization is publicly available in \cite{LeanFormalization}.

By the mean value theorem every secant slope lies between $(1-\eps)\lambda$ and $(1+\eps)\lambda$. In particular $C$ and $C+C+C$ are bi-Lipschitz measure universal. Three disjoint Cantor subsets of $C$ also give an example with distinct summands, since their sum lies in $C+C+C$.

Geometric sequences illustrate how the class of maps affects the answer. For $0<q<1$ the sequence $(q^j)_{j\ge1}$ meets the hypothesis of \cite[Theorem~1.1]{FLX} with $N=1$. Yet a compact subset of $[0,1]$ of measure arbitrarily close to one can avoid all its affine copies. OpenAI obtained this first for $q=1/2$ \cite[Theorem~1.1]{Dyadic} and then for every fixed $q$ \cite[Theorem~1.1]{Geometric}. Iosevich and Yavicoli \cite[Theorem~1.1 and \S1.1]{IY} explain how a finite tree of random tests controls the continuum of dilations. Jiang and Xi \cite[Theorem~1.1]{JX} adapt this method to positive null sequences with $\liminf_j x_{j+1}/x_j>0$. In another direction, Burgin, Gao and Yip \cite[Theorem~1.3]{BGY} show that for a strictly decreasing positive null sequence of positive Assouad dimension one can even avoid images of every tail under functions analytic and nonconstant near zero.

For sums the affine obstruction can persist however quickly the summands tend to zero. Bourgain \cite[abstract]{Bourgain} proved that for each triple of infinite sets some set of positive measure contains no affine copy of their sum. For two summands, Mora Cuellar, Iosevich, Kulkarni, Rojas Aravena and Yavicoli \cite[Corollary~6(a)]{MIKRY} prove affine avoidance for the sum or difference of a geometric sequence $\{ar^n:n\ge1\}$, where $a\ne0$ and $0<|r|<1$, and any infinite set. Ganz \cite[Theorem~1.1 and Corollary~7.2]{Ganz} reports that for any two infinite sets a single positive-measure target can avoid every sum of their separate bi-Lipschitz images, including all independent nonzero dilations. In our result the map acts after addition, so $f(x+y)$ need not split into a function of $x$ plus a function of $y$. Mooroogen and Yavicoli \cite[Theorem~4.4]{MY} prove a related avoidance theorem on products of $r\ge3$ sets accumulating at zero. They require uniform bi-Lipschitz bounds in each variable separately and a decomposition into functions each involving at most $r-2$ variables. The map $(x_1,\ldots,x_r)\mapsto f(x_1+\cdots+x_r)$ need not admit such a decomposition.

For a single Cantor set $C$, the difficulty of affine avoidance lies in treating all scales at once. Erd\H{o}s, Kunen and Mauldin \cite[Theorem~1]{EKM} proved that there is a null perfect set $M$ with $C+M=\R$. Thus every translate of $C$ meets $-M$, since $-t=x+y$ with $x\in C$ and $y\in M$ gives $t+x=-y$. Applying the same argument to $\lambda C$ may change $M$. For any infinite set, Kolountzakis \cite[abstract]{Kol} obtained a single positive-measure target for which the set of admissible scales is null. Kulkarni and Mora Cu\'ellar \cite[Theorem~1.2]{KM} make this exceptional set have modified Fourier dimension zero as well. For Cantor sets, Maxmud and Suomala \cite[Corollary~1.4]{MS} use tree percolation to construct a null set meeting $t+\lambda C$ for almost every pair $(t,\lambda)$.

Gallagher, Lai and Weber \cite[Theorem~1.5]{GLW} constructed a dense $G_\delta$ set of full measure containing no Cantor set of positive Newhouse thickness. Since bi-Lipschitz maps preserve positivity of thickness, Feng, Lai and Xiong \cite[after Theorem~1.4]{FLX} observed that any Cantor set answering their question must have thickness zero. For individual thin sets, Kolountzakis \cite[Theorem~1.3]{KolC} obtained a set of full measure in $[0,1]$ avoiding affine copies of a prescribed symmetric Cantor set when its level lengths $\ell_n$ satisfy, for instance, $-\log\ell_n=O(n^2)$. Shmerkin and Yavicoli \cite[Theorem~1.3]{SY} obtained affine avoidance in a set of full measure on the line when the logarithmic Hausdorff dimension exceeds one or the logarithmic packing dimension exceeds two.

For an arbitrary Cantor set $C$, Jung and Lai \cite[Theorem~8.1]{JL} found a dense $G_\delta$ set avoiding all its images under $C^1$ local diffeomorphisms of the line. By Theorem~\ref{thm:main}, for our $C$ such a target must be null. Shmerkin and Yavicoli \cite[Corollary~1.5]{SY} give, for each Cantor set $C$, a common set of full measure in which each bi-Lipschitz image of $C$ has only a null set of admissible translations. Existence of one placement is compatible with this conclusion.
Yavicoli \cite[Theorem~1.2 and Proposition~4.2]{Y} obtains full-measure sets avoiding all diffeomorphic images of a prescribed Cantor set for locally H\"older continuous derivatives of any positive exponent, and for any prescribed countable union of compact $C^1$ families. Section~\ref{sec:rates} gives an exact criterion for restricting the moduli of continuity in \eqref{eq:goal}.

\subsection{One split at a time}

The placements in \eqref{eq:goal} require all sufficiently short secants of the map on $S$ to have slope close to $\lambda$. We obtain this by separating the scales at which new choices arise. In the usual ternary Cantor construction the two intervals remaining after the first deletion split at the same scale. In the breadth-first example of Figure~\ref{fig:tree}, the split in the right interval occurs at a much smaller scale than the split in the left one. We repeat this separation throughout the tree.

We number the vertices of the full rooted binary tree $v_1,v_2,\ldots$ with parents before children. Each vertex has a left child and a right child. We assign $v_j$ a length $r_j$ with
\begin{equation}\label{eq:lengths}
 r_j>0,\qquad r_{j+1}\le r_j/2,\qquad
 \sum_{j\ge1}\frac{r_{j+1}}{r_j}<\infty .
\end{equation}
The value of an infinite path is the sum of $r_j$ over all vertices where it turns right. We denote the set of values by $C_0$. For instance, we can number the vertices in order of increasing depth, from left to right at each depth, and take $r_j=2^{-j^2}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\coordinate (a) at (0,0);
\coordinate (b) at (-2.9,-.95);
\coordinate (c) at (2.9,-.95);
\draw (b)--(a)--(c);
\draw (b)--(-4.35,-1.9) (b)--(-1.45,-1.9);
\draw (c)--(1.45,-1.9) (c)--(4.35,-1.9);
\foreach \p/\q in {a/1,b/2,c/3} {
 \fill (\p) circle (1.7pt);
 \node[above,fill=white,inner sep=1.5pt] at (\p) {$v_{\q}$};
}
\node[above right] at (1.45,-.475) {$+r_1$};
\node[above right] at (-2.175,-1.425) {$+r_2$};
\node[above right] at (3.625,-1.425) {$+r_3$};
\foreach \x/\z in {-4.35/0,-1.45/r_2,1.45/r_1,4.35/{r_1+r_3}} {
 \draw (\x,-1.9) circle (2pt);
 \node[below] at (\x,-2) {$\z$};
}
\end{tikzpicture}
\caption{The four partial values after three splits in breadth-first order, left child first. The left and right subtrees first branch at different scales, $r_2$ and $r_3$.}\label{fig:tree}
\end{figure}

After the first $J$ vertices have split, the $J+1$ current ends form the \emph{frontier} (Figure~\ref{fig:tree}). We write $C_J^*$ for the set of partial values through this cut. The remaining sum is between zero and $\sum_{j>J}r_j\le r_J$. Thus the path map is continuous and its image is compact. Following any path to a late vertex and taking either exit followed by left turns gives two distinct values arbitrarily near the original value. Finally $J+1$ intervals of length $r_J$ cover $C_0$, so it has measure zero. This proves that $C_0$ is Cantor.
The cover also controls the sums. For $a\ne0$, the set $S_a(C_0)$ is covered by at most $(J+1)^h$ intervals of length $r_J\sum_\nu |a_\nu|$. It is compact, null and perfect, since a variable with nonzero coefficient can be varied in a perfect set. Hence it too is Cantor.

\begin{proposition}\label{prop:tree}
For every enumeration and lengths satisfying \eqref{eq:lengths}, the set $C_0$ has the property of Theorem~\ref{thm:main}.
\end{proposition}

In $C_0-C_0$ every diagonal pair represents zero. With real coefficients there is a further difficulty. Two partial sums may be distinct yet much closer than the last length used, so a placement based on their first different choices can distort their distance by an arbitrarily large factor. In Section~\ref{sec:tails} we show that sufficiently close prefixes differ by exactly the difference of two permitted tails. This lets us continue both sums from a common starting point.

A split at $x$ must move $x+y_1$ and $x+y_2$ by the same amount for every pair $y_1,y_2$ in another summand. In Section~\ref{sec:placement} we use the same random variable at $x$ to test all these placements. If they cannot be made in order, a definite fraction of the target must be missing. The fraction is independent of how many successive splits we consider, so in Section~\ref{sec:limit} we can wait for higher density before demanding more accurate slopes. We then realize the tree inside $P$.

For separately constructed summands we give a second proof in Section~\ref{sec:forest}. It allows even nonsummable ratios of consecutive lengths tending to zero. In Section~\ref{sec:rates} we prove that no countable list of rates of continuity for $f'$ suffices, and characterize the families of rates that do suffice.

\section{Partial sums and their continuations}\label{sec:tails}

A translation places the singleton $S_0(C_0)=\{0\}$ in any nonempty target. We therefore fix $h\ge1$ and $a\ne0$. We denote the finite set of prefixes by $Q_J=S_a(C_J^*)$ and write $\mathcal T_J$ for the set of ordinary tails, that is, the contributions to a sum on $h$ paths from turns after vertex $J$. These paths can start at any frontier vertices.

\subsection{A cancellation lemma}

An infinite tail may cancel an early term exactly, leaving arbitrarily small discrepancies at finite cuts. In that case the tail itself supplies the correction to the truncation. Compactness lets us handle every near coincidence in this way.

\begin{lemma}\label{lem:absorb}
There exists $\sigma\in(0,1]$ such that for all sufficiently large $J$,
\[
 (Q_J-Q_J)\cap(-\sigma r_J,\sigma r_J)
       \ \subset\ \mathcal T_J-\mathcal T_J .
\]
\end{lemma}
\begin{proof}
We consider the digit sequences of differences of two sums on $h$ paths each. Their digits belong to the finite set
\[
 D=\left\{\sum_{\nu=1}^h a_\nu e_\nu:e_\nu\in\{-1,0,1\}\right\}.
\]
The family of sequences is compact in the product topology, since each digit is determined by finitely many path choices. Evaluation $(d_j)\mapsto\sum_j d_jr_j$ is continuous by uniform convergence.

Let $\mu>0$ be the least distance between distinct digits of $D$. By \eqref{eq:lengths} we may fix $m$ such that for every $k>m$,
\[
 2\max_{d\in D}|d|\sum_{j>k}r_j\le \tfrac12\mu r_k .
\]
Thus two sequences that first differ at $k>m$ have values at distance at least $\mu r_k/2$. We partition the family by its first $m$ digits. Each of the finitely many classes has a compact set of values. Those omitting zero have a common positive distance from zero, if there are any.

With $\sigma=\min(1,\mu/2)$, all sufficiently large $J>m$ satisfy the following condition. Any class with a value of magnitude less than $\sigma r_J$ also has a value zero. In particular, if $q-q'\in Q_J-Q_J$ has this magnitude, we may realize the difference by a sequence terminating at $J$ with only left turns afterwards. In the same class there is a sequence of value zero. These two sequences must agree through $J$, since a first disagreement at $m<k\le J$ would separate their values by at least $\sigma r_J$. The negative tail of the zero representation is therefore exactly $q-q'$. It is the difference of two ordinary tails.
\end{proof}

We choose a maximal $\sigma r_J$-separated subset $R_J$ of $Q_J$. Lemma~\ref{lem:absorb} gives
\begin{equation}\label{eq:three}
 S_a(C_0)\subset R_J+\mathcal T_J+\mathcal T_J-\mathcal T_J .
\end{equation}
Indeed, we replace each prefix by a representative at distance less than $\sigma r_J$, and write the difference as in the lemma. The two correcting tails may come from paths unrelated to the representative. We therefore need a rule for generating all three tails from the same starting data.

\subsection{Integer labels on the frontier}

We choose $\beta\in\R^d$ with coordinates linearly independent over $\mathbb Q$ and $c_\nu\in\Z^d$ such that $a_\nu=\beta\cdot c_\nu$. Such a choice follows by dividing a basis of the rational span of the coefficients by a common denominator of their coordinates. We set
\[
             K=6\sum_{\nu=1}^h\|c_\nu\|_1.
\]
A \emph{state} assigns a vector $m_u\in\Z^d$ to each frontier vertex $u$, subject to
\begin{equation}\label{eq:bounds}
         \sum_u m_u=0,\qquad \sum_u\|m_u\|_1\le K .
\end{equation}
At $v_j$ with label $m$ we replace that label by $m-l,l$ on the left and right children, respectively. Each $l\in\Z^d$ that preserves \eqref{eq:bounds} is allowed. The resulting digit is $\beta\cdot l$ and its contribution to the value is $(\beta\cdot l)r_j$. The possible digits form a subset of
\[
       \cD=\{\beta\cdot l:l\in\Z^d,\ \|l\|_1\le K\}.
\]
A digit determines $l$ uniquely. In particular, given an initial state, the successive digits determine all later states.

The zero state at the cut $J$ can generate every member of $\mathcal T_J+\mathcal T_J-\mathcal T_J$. To see this, we follow the paths of the three tails with vector weights $c_\nu,c_\nu,-c_\nu$, respectively. Their weight norms sum to $K/2$. For each such path we introduce another starting at the same frontier vertex with opposite weight and going left forever. This gives total norm $K$ and zero vector sum at each starting vertex. The label at each later vertex is the sum of the weights of the paths passing through it. The triangle inequality gives \eqref{eq:bounds}, and the right-child weight records exactly the numerical contribution at that step. This explains the factor six in $K$.

For a state let
\[
             b=\frac12\left(K-\sum_u\|m_u\|_1\right).
\]
It is a nonnegative integer since the vectors sum to zero. It counts the pairs of opposite unit weights that could still be added without exceeding the norm bound. A split decreases $b$ by
\begin{equation}\label{eq:cost}
 \frac{\|m-l\|_1+\|l\|_1-\|m\|_1}{2}
   =\sum_{i=1}^d\operatorname{dist}
       \bigl(l_i,[\min(0,m_i),\max(0,m_i)]\bigr).
\end{equation}
This follows coordinate by coordinate from the excess length of the route from $0$ to $m_i$ through $l_i$. We call a digit \emph{central} for this split if it preserves $b$, and \emph{outer} if it decreases $b$. The choice $l=0$ is always central. For $d>1$ an outer digit can lie between two central digits in the real ordering. For instance, if $\beta=(1,\sqrt2)$ and $m=(2,0)$, the digit $\sqrt2$ lies between the central digits $1$ and $2$ but costs one pair.

\section{Placing an ordered family of digits}\label{sec:placement}

Suppose the digits at a split are $e_0<\cdots<e_m$. In an interval divided into $N$ equal cells, the possible locations of digit $e_j$ form a list $I_j$. A cell belongs to this list if it can accommodate all continuations of that digit. To control secant slopes we want the difference in cell indices to be nearly proportional to $e_j-e_{j-1}$.

There is a reason to allow an interval of steps even when the digits are fixed. If two lists consist of all the odd sites, they have half the grid in common but admit no placement with step one. A choice of step one or two suffices as soon as $N\ge3$. The next lemma relates a failure of placement to the number of sites that are missing from several lists. We write $[d,D]_{\Z}=[d,D]\cap\Z$ and $x_+=\max(x,0)$.

\begin{lemma}\label{chain}
Let $I_0,\ldots,I_m\subset\{1,\ldots,N\}$ and let $d_j,D_j$ be integers with $1\le d_j<D_j$ and $\sum_{j=1}^mD_j\le B$ for an integer $B\ge2$. Suppose there are no $i_j\in I_j$ with $d_j\le i_j-i_{j-1}\le D_j$ for $1\le j\le m$. For each site $i$ let $L_i$ count the lists omitting it, and let $S=\#\{i:L_i=0\}$. Then
\begin{equation}\label{expand}
       \sum_{i=1}^N(L_i-1)_+\ge(1+1/B)S-B .
\end{equation}
\end{lemma}
\begin{proof}
We count reachable positions after each step. Starting at $P_0=I_0$, we have the possible positions before and after imposing the next list,
\[
       A_j=P_{j-1}+[d_j,D_j]_{\Z}, \qquad P_j=A_j\cap I_j .
\]
The hypothesis says $P_m=\varnothing$. Here and below $|\cdot|$ on a finite set of indices denotes cardinality. Of the $|P_{j-1}|+\gamma_j$ positions in $A_j$, where $\gamma_j=|A_j|-|P_{j-1}|$, at most $D_j$ lie beyond $N$ and at most $N-|I_j|$ others are lost. Summing the resulting inequalities gives
\[
        \sum_i L_i=\sum_{j=0}^m (N-|I_j|)\ge N+\sum_{j=1}^m \gamma_j-B .
\]

Every site common to all the lists must disappear from the reachable set at some step. At its first disappearance it lies in $P_{j-1}\setminus A_j$, since its own list permits it. If $A_j$ has $c_j$ runs of consecutive integers, then
\[
 |P_{j-1}\setminus A_j|\le |(A_j-d_j)\setminus A_j|\le d_jc_j,
 \qquad \gamma_j\ge (D_j-d_j)c_j .
\]
Indeed, if the least and greatest contributors to a run are $u$ and $v$, its length is $v-u+1+D_j-d_j$ and it has at most $v-u+1$ contributors. Since $D_j-d_j\ge1$, these bounds give $S\le B\sum_j \gamma_j$. Subtracting $N-S$ from the previous display for $\sum_i L_i$ proves \eqref{expand}. The argument includes $m=0$, when $I_0$ is empty.
\end{proof}

\subsection{A random test for several states}

The number of states grows with the number of vertices on the frontier. We need a way to measure a collection of states that gives even a singleton a fixed positive weight and the entire collection weight at most one.

At each vertex and in each coordinate independently, we choose a nonnegative integer $Z$ with $\PP(Z\ge t)=p^t$ for integers $t\ge0$, where $0<p<1$. A state passes the test if every entry of every label is at most the corresponding $Z$ in absolute value. In vector notation the demand at a vertex with label $m$ is $|m|=(|m_1|,\ldots,|m_d|)$. At a central split the demands of the children satisfy
\[
             |m-l|+|l|=|m| .
\]
Consequently a specified pair of children passes with the same probability as its parent. For a union of events there is an inequality in the direction we need.

\begin{lemma}\label{compress}
Let $\mathcal A$ be a finite set of pairs of nonnegative integer vectors and let $Z_0,Z_1,Z_2$ be independent vectors with the law just defined. In the coordinatewise order,
\[
 \PP\{\exists(u,v)\in\mathcal A: Z_1\ge u,\ Z_2\ge v\}
 \ \ge\ \PP\{\exists(u,v)\in\mathcal A:Z_0\ge u+v\}.
\]
\end{lemma}
\begin{proof}
We replace the separate tests by a single test in one coordinate at a time. Conditional on the other coordinates, only pairs passing all those tests remain. For a nonempty remaining list, the probability before replacement is at least $\max_{(u,v)}p^{u_i+v_i}$, the largest individual probability. After replacement this is the exact probability, since the thresholds in coordinate $i$ are totally ordered. Both probabilities are zero for an empty list.
\end{proof}

There is also a lower bound on the gain from one more demand if the demands are pairwise incomparable. Given at most $R$ previous demands, the probability that $w$ passes but all previous ones fail is at least
\begin{equation}\label{gain}
                 (1-Rp)p^{\|w\|_1}.
\end{equation}
Indeed, for each previous demand the coordinatewise maximum with $w$ has norm at least $\|w\|_1+1$. The union bound gives \eqref{gain} in any dimension, in particular for the concatenation of two child demands.

\subsection{A bound independent of the number of splits}

We now consider a finite block of consecutive vertices. At the split of vertex $j$ each target cell is divided into $N_j$ equal closed subintervals with disjoint interiors. Each pair of consecutive letters in the full alphabet $\cD$ has an integer step interval as in Lemma~\ref{chain}, with the sum of all upper ends at most $B$. The allowed interval between any two letters is the sum of the intervening intervals, even if some intervening letters are unavailable in the current state. Each integer in the sum interval is a sum of admissible steps, since adding integer intervals leaves no holes.

Given a set of good final cells, we say that a state \emph{fits} a final cell if the cell is good. At an earlier split a state fits if its allowed digits admit an ordered placement in the child cells with the required steps, each successor state fitting its assigned cell. We call a state that does not fit a failing state. We write $A_*=\#\cD$.

\smallskip
\noindent\emph{Two digits at the last split.}
Suppose $d=1$, $\beta=1$, $K=6$ and the labels are $1,-1,2,-2$. We split the vertex labelled $1$. Since $b=0$, the only choices are $l=0,1$, giving the child demands $(1,0)$ and $(0,1)$. Let the step between these digits be one or two sites. In a row of $3q$ final cells suppose that only sites $1,4,\ldots,3q-2$ are good. Both digits fit at every good site, yet the state fails because no two good sites have the required spacing.

Conditional on the unchanged labels passing, the parent passes with probability $p$. At a good site neither successor fails. At either of the next two sites both fail, and the probability that at least one of them passes the test is $1-(1-p)^2$. Thus the average probability of detecting a failing successor is
\[
            \frac{2(2p-p^2)}3=p+\frac{p(1-2p)}3\ge p
            \qquad (p\le 1/2).
\]
Counting only one failure at each bad site would give $2p/3$. The second failure at each of two sites makes up for the site where both digits fit. Lemma~\ref{chain} gives the corresponding count for arbitrary lists, up to a loss at the ends of the row.

The gain $1+1/B$ in Lemma~\ref{chain} can absorb a fractional
loss of at most $1/(B+1)$ from overlapping events. There are at
most $A_*^2$ pairs to compare, so we set $A_*^2p=1/(2B)\le1/(B+1)$.
The smaller factor $\alpha$ below pays for discarding neighborhoods
of sites where a smaller demand already fails.

\begin{lemma}\label{blocklemma}
With
\[
      p=\frac1{2BA_*^2},\qquad
      \alpha=\frac{p^K}{A_*(2B+1)+1},\qquad
      c=\alpha^{K/2}p^K ,
\]
a failure in the initial cell implies that at least a fraction
\[
                 c-3A_*B\sum_j N_j^{-1}
\]
of the final cells are bad.
\end{lemma}

\begin{proof}
An outer digit uses up a pair. If the resulting state fails in a child cell, we want that failure to carry more weight than the one in the parent. We therefore count the fewest pairs left in any failing state.
For each cell $I$ in which some state fails, we consider the least value $b$ of the number of remaining pairs among failing states. Let $\mathcal B$ be the family of failing states attaining this minimum. We give $I$ weight
\[
       W(I)=\alpha^b \PP\{\text{some state in }\mathcal B
                                      \text{ passes the test}\}.
\]
Cells without failures have weight zero. A single state passes with probability $p^{\sum_u\|m_u\|_1}\ge p^K$, so every positive weight lies in $[c,1]$. The factor $\alpha^b$ gives extra weight to failures arising from outer digits, since these decrease $b$.

For $N$ child cells $I_i$ of $I$, the inequality to be proved is
\begin{equation}\label{push}
             \frac1N\sum_i W(I_i)\ge W(I)-\frac{3A_*B}N .
\end{equation}
We may assume $W(I)>0$. Let $H$ consist of indices where a state with fewer than $b$ pairs remaining fails. For all $i$, let $P_i$ be the probability that a failing state with exactly $b$ pairs remaining passes the test in $I_i$. Outside $H$ we have $W(I_i)/\alpha^b\ge P_i$. For $i\in H$ the minimum is at most $b-1$, so
\begin{equation}\label{pay}
             W(I_i)/\alpha^b\ge p^K/\alpha\ge P_i+2B+1 .
\end{equation}

\smallskip
\noindent\emph{Conditioning.}
We use the same random tests on the unchanged vertices before and after the split, and condition on them. Among states in $\mathcal B$ passing these tests, the probability of success at the splitting vertex depends only on the coordinatewise minimal demands $w=|m|$. For each distinct minimal demand we retain one representative state. There are at most $A_*$ of them because $m$ is determined by $\beta\cdot m\in\cD$. We write $U$ for the conditional probability that at least one of these minimal demands passes. Its mean is $W(I)/\alpha^b$.

\smallskip
\noindent\emph{Placement of the central digits.}
For a representative with demand $w$, each digit gives a list of sites where its successor fits. No admissible placement of these lists exists. We claim that the central digits alone still have no placement if we delete from each of their lists the set $V$ consisting of the first and last $B$ sites and all sites at distance at most $B$ from $H$. In particular,
\[
                 |V|\le 2B+(2B+1)|H|.
\]
Indeed, a placement of the remaining lists extends to the outer digits. Between two central digits the chosen step decomposes into admissible steps, and on the two ends we may use any admissible steps. There is a central digit at $l=0$. Every inserted digit is within $B$ sites of a retained digit and hence lies in the grid and outside $H$. Its successor has fewer than $b$ pairs by \eqref{eq:cost}, so it fits. This contradicts failure of the representative.

\smallskip
\noindent\emph{Averaging over sites.}
Let $L_i(w)$ count the central digits of the representative whose shortened lists omit site $i$. For each $w$ with $L_i(w)>0$ we first consider just one such digit. Lemma~\ref{compress} gives a conditional probability of at least
\[
              U-\sum_{w:L_i(w)=0}p^{\|w\|_1}
\]
that some corresponding pair of child demands passes. The subtraction bounds the chance that a parent demand omitted in this count passes.

The child demands, considered as concatenated vectors, are incomparable even when we include all the other missing central digits. Indeed, a comparison between different representatives gives a comparison of their parent demands by adding the two child vectors. For one representative the sums are equal, and the vectors are distinct because centrality fixes the sign of each nonzero coordinate of $l$ from $m$. There are at most $A_*^2$ vectors in all, so by \eqref{gain} the additional digits increase the probability by at least
\[
          (1-A_*^2p)\sum_w (L_i(w)-1)_+p^{\|w\|_1}.
\]

For $S_w=\#\{i:L_i(w)=0\}$, Lemma~\ref{chain} bounds the total loss for demand $w$ over all sites, after this increase, by
\[
 p^{\|w\|_1}\left[S_w-(1-A_*^2p)
                 \left((1+1/B)S_w-B\right)\right]\le B ,
\]
since $(1-A_*^2p)(1+1/B)\ge1$. Thus the average loss is at most $A_*B/N$. At every site outside $V$ each event counted gives a failing successor with $b$ pairs remaining. Discarding $V$ costs at most $|V|/N$ in the average, so on removing the conditioning we obtain
\[
             \frac1N\sum_iP_i\ge
             W(I)/\alpha^b-\frac{3A_*B}N-\frac{(2B+1)|H|}N .
\]
The surplus in \eqref{pay} cancels the last term. Multiplication by $\alpha^b\le1$ now gives \eqref{push}. Iterating \eqref{push} through the block proves the lemma because the terminal weight is at most the indicator of a bad cell.
\end{proof}

\section{Passage to the limit}\label{sec:limit}

Increasing the accuracy of the step intervals reduces the fraction of bad cells that we can tolerate. We hold the accuracy fixed for a block of splits whose length depends on the target. Since Lemma~\ref{blocklemma} only charges the reciprocals of the subdivision counts, summability in \eqref{eq:lengths} lets the block be as long as necessary.

\subsection{A map from its short secants}

The following interpolation will also apply to sums constructed from distinct trees. For a function $g$ on a compact set $S$ and distinct $x,y\in S$, we write $s_g(x,y)=(g(y)-g(x))/(y-x)$.

\begin{lemma}\label{lem:extension}
Let $S\subset\R$ be nonempty and compact, $g\colon S\to\R$, $\lambda_0>0$ and $0<\theta<2/3$. If $|s_g(x,y)/\lambda_0-1|\le\theta$ for all distinct $x,y\in S$ and $s_g(x,y)$ tends uniformly to $\lambda_0$ as $|x-y|\to0$, then $g$ has an increasing $C^1$ extension to a diffeomorphism of $\R$ with derivative $\lambda_0$ on $S$ and relative derivative error at most $3\theta/2$ everywhere.
\end{lemma}
\begin{proof}
On each exterior ray we extend $g$ linearly with slope $\lambda_0$. On a bounded complementary interval $(u,v)$ we integrate from $g(u)$ the derivative
\[
     \lambda_0+6\big(s_g(u,v)-\lambda_0\big)t(1-t),
                    \qquad t=\frac{x-u}{v-u}.
\]
Since $6t(1-t)$ has mean one, vanishes at the endpoints and is bounded by $3/2$, the extension has the prescribed value at $v$ and the required derivative bound on the gap.

For $x\in S$ a secant ending in a gap is a weighted average of the secant to the intervening endpoint and the secant from there into the gap, omitting any piece of length zero. The first slope tends to $\lambda_0$ by hypothesis. For gaps of lengths tending to zero the displayed derivatives converge uniformly to $\lambda_0$. Among gaps longer than any fixed positive length there are only finitely many, and the endpoint derivatives there are $\lambda_0$. These observations give both differentiability at $x$ and continuity of the derivative there. The derivative is bounded away from zero, and the exterior rays give surjectivity.
\end{proof}

\subsection{Subdivision and density}

\begin{proof}[Proof of Proposition~\ref{prop:tree}]
A positive affine change of source or target multiplies all slopes and the reference slope by a common factor. We therefore normalize $a$ and $\beta$ by the same positive multiplier so that $\cD\subset[-1,1]$. For these coefficients let $\sigma$ be given by Lemma~\ref{lem:absorb}, and write $\Delta_j=\sigma r_j$. Let $\omega$ be the smallest spacing between letters of $\cD$.

We choose integers $L_1>100(A_*+1)/(\omega\eps)$ and $L_{i+1}=2L_i$. In block $i$, the step interval for consecutive letters a distance $g$ apart is
\[
            [\lfloor L_i g\rfloor-1,\lfloor L_i g\rfloor+2]_{\Z}.
\]
All lower ends are positive, and the sum of upper ends is at most $B_i=2L_i+2A_*$ since the alphabet has diameter at most two. With $B=B_i$ let $c_i$ be the constant in Lemma~\ref{blocklemma}. We use density threshold $1-\delta_i$ where $\delta_i=c_i/8$.

The prefixes in all $Q_j$ are uniformly bounded. Thus there is a reference slope $\lambda_0>0$ such that $\lambda_0r_1<1/8$ and $1/2+\lambda_0 q\in[1/4,3/4]$ for all prefixes $q$.

\smallskip
\noindent\emph{Widths.}
Block $i$ consists of vertices $J_{i-1}<j\le J_i$. We specify how far out each block has to start before choosing its end. At the starting cut $J=J_{i-1}$ we require
\begin{equation}\label{tail}
  6A_*B_i\sum_{j>J}\frac{r_j}{r_{j-1}}<\frac{c_i}8,\qquad
             2\sum_{l>j}r_l\le\frac{r_j}{L_i}\quad(j\ge J).
\end{equation}
For fixed $i$ both hold eventually by \eqref{eq:lengths} and $\sum_{l>j}r_l\le2r_{j+1}$. We choose $J_0$ large enough for Lemma~\ref{lem:absorb}, for \eqref{tail} with $i=1$ and for
\begin{equation}\label{initial}
        3A_*B_1\frac{r_{J_0+1}}{\Delta_{J_0}}<\frac{c_1}8,\qquad
                 2\sum_{l>J_0}r_l\le\frac{\Delta_{J_0}}{L_1}.
\end{equation}
The latter is possible since $\sigma$ is fixed and $r_{j+1}/r_j\to0$.

Each representative $q\in R_{J_0}$ receives the cell with left endpoint $1/2+\lambda_0q$ and width $w_{J_0}=\lambda_0\Delta_{J_0}/L_1$. These cells lie in $[0,1]$ and are disjoint by separation. At split $j$ in block $i$ we use
\[
       N_j=\left\lceil\frac{w_{j-1}L_i}{\lambda_0r_j}\right\rceil,
       \qquad w_j=\frac{w_{j-1}}{N_j}.
\]
For any choice of ends respecting \eqref{tail}, these widths satisfy
\begin{equation}\label{width}
       L_i\le\frac{\lambda_0r_j}{w_j}\le L_i+1,\qquad
       3A_*B_i\sum_{j=J_{i-1}+1}^{J_i}\frac1{N_j}<\frac{c_i}4 .
\end{equation}
Indeed the excess over $L_i$ is bounded by $\lambda_0r_j/w_{j-1}$. At the very first split \eqref{initial} bounds this by one, and $1/N_j\le r_j/\Delta_{J_0}$. At every subsequent split the preceding width bound gives
\[
        \frac{\lambda_0r_j}{w_{j-1}}\le
           (L_i+1)\frac{r_j}{r_{j-1}}\le1
\]
by \eqref{tail}, including at a change of block since the $L_i$ increase. Thus $1/N_j\le2r_j/r_{j-1}$ except at the very first split, and summation gives \eqref{width}.

\smallskip
\noindent\emph{Block ends.}
The mesh estimate holds however long we continue the block. We can therefore wait until one subdivision meets the next density requirement in all the starting cells at once.
By inner regularity and the Lebesgue density theorem, a positive affine image of a compact portion of $E$ gives a compact $F\subset[0,1]$ with $1-|F|<\delta_1w_{J_0}$. In fact we may restrict a compact positive-measure subset of $E$ to a sufficiently small closed interval around a density point and map that interval onto $[0,1]$. Every initial cell then has $F$-density at least $1-\delta_1$.

Suppose the starting cells for block $i$ have been determined. In each such cell $I$ of density at least $1-\delta_i$, we want more than a fraction $1-2\delta_i$ of its final cells to have density at least $1-\delta_{i+1}$. As the trial end tends to infinity, the union of the subcells meeting $F$ has length tending to $|I\cap F|$, since the mesh tends to zero and $F$ is compact. Among these subcells the ones failing the new threshold have total length bounded by the excess length divided by $\delta_{i+1}$. Cells missing $F$ altogether have total length at most $\delta_i|I|$. Since there are only finitely many starting cells we may choose one end $J_i>J_{i-1}$ giving the desired fraction in all qualifying cells and satisfying \eqref{tail} for block $i+1$.

With the new threshold defining the good cells, Lemma~\ref{blocklemma} and \eqref{width} imply that every state fits in each qualifying cell. A failure requires a bad fraction at least $3c_i/4$, whereas the fraction is below $2\delta_i=c_i/4$. We start with the zero state in each representative's cell and fix a successful placement for the block. At each assigned final cell we repeat with the state reached there. Every infinite sequence of admitted digits determines nested cells whose widths tend to zero. Their common point belongs to $F$ because at every block end the cell meets $F$.

\smallskip
\noindent\emph{Slopes.}
By \eqref{eq:three} and the construction of the zero state, every point of $S_a(C_0)$ has a representation
\[
             x=q+\sum_{j>J_0}e_jr_j
\]
with $q\in R_{J_0}$ and admitted digits $e_j$. We assign it the point just obtained from those digits. We verify at once that this assignment is well defined and has the required secants.

For two representations with the same $q$ the cells agree until the first different digit, since a digit determines the next state. Suppose the difference first occurs at $j$ in block $i$, with the larger digit exceeding the smaller by $g\ge\omega$. Let $D$ and $D'$ be the signed differences of source and image values in this order. By \eqref{tail} and the definition of the steps,
\[
       |D/r_j-g|\le 1/L_i,\qquad
       |D'/w_j-L_i g|\le2A_*+1.
\]
There are at most $A_*-1$ intervening steps, each with error at most two, and the positions within the cells account for at most one more unit. Since $g\le2$, \eqref{width} gives $|D'/(\lambda_0r_j)-g|\le(2A_*+3)/L_i$. Thus $D>0$ and
\[
      \left|\frac{D'}{\lambda_0D}-1\right|
            \le\frac{2A_*+4}{L_i(g-1/L_i)}
            \le\frac{4A_*+8}{\omega L_i}.
\]
For distinct representatives with positive difference $d\ge\Delta_{J_0}$ the bounds are $|D-d|\le\Delta_{J_0}/L_1$ and $|D'/\lambda_0-d|\le\Delta_{J_0}/L_1$ by \eqref{initial} and the initial cell widths. These give the same relative bound with $i=1$.

Consequently distinct representations by a representative and its digit sequence give distinct real values. Any two path tuples giving the same value therefore have the same assigned image. First differences up through any fixed block give a positive minimum separation, so the secant slopes tend uniformly to $\lambda_0$ at small distances. Lemma~\ref{lem:extension} now gives relative derivative error at most $3(4A_*+8)/(2\omega L_1)<\eps$. Undoing the two affine changes gives \eqref{eq:goal}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every open interval meeting $P$ contains uncountably many points of $P$. Indeed, by perfectness we can nest pairs of disjoint closed subintervals of vanishing lengths with interiors meeting $P$, and each infinite path yields a different point by closedness. Only countably many points of $P$ are isolated from the right, since the empty intervals immediately to their right contain distinct rationals.

We start at a right accumulation point $x_0\in P$. Each left child inherits the point of its parent. For the right child at vertex $j$ we choose another right accumulation point of $P$ a distance $r_j$ to the right. The preceding paragraph allows arbitrarily small choices, so we may impose $r_{j+1}\le2^{-j-1}r_j$. Every path limit lies in $P$, whence $C=x_0+C_0\subset P$. Since $S_a(C)$ is a translate of $S_a(C_0)$ by $x_0\sum_\nu a_\nu$, Proposition~\ref{prop:tree} applies.
\end{proof}

\section{Sums of separately constructed Cantor sets}\label{sec:forest}

For distinct trees a split separates two values in a prescribed order without any possibility of cancellation. We can then let neighboring placements overlap. Each extra position at an end of a run offsets a boundary loss in the count, and this removes the summability condition on the ratios.

\begin{theorem}\label{thm:forest}
Suppose the vertices of $m\ge1$ disjoint copies of the infinite rooted binary tree with two children at every vertex are numbered in one sequence with parents before children, and vertex $k$ has a positive length $d_k$ satisfying
\[
       \sum_k d_k<1/4,\qquad
       \rho_k=d_{k+1}/d_k\le1/4,\qquad \rho_k\to0 .
\]
Let $K_i$ consist of the path values in tree $i$, adding $d_k$ for a right turn at $k$. Each $K_i$ and their sum $S=K_1+\cdots+K_m$ are Cantor sets containing zero, and for every measurable $E$ of positive measure and every $0<\eps<1$ there exist $\lambda>0$ and an increasing $C^1$ diffeomorphism $f$ of $\R$ satisfying \eqref{eq:goal}.
\end{theorem}

The theorem applies, for instance, to $d_1=1/16$ and $\rho_k=1/(k+4)$. We can also arrange for $K_1$ to contain the sequence $a_i=2^{-2^{i+1}}$. For this purpose we set
\[
             d_{2i-1}=a_i,\qquad d_{2i}=\sqrt{a_i a_{i+1}} .
\]
The two successive ratios are both $\sqrt{a_i}\le1/4$, and the total length is at most $4a_1/3$. The odd indices go to the vertices along the all-left path of the first tree, starting at its root. At each even index we visit the first unused eligible vertex off this path in a list ordered by depth. There is always at least the new right child, and every vertex is reached since only finitely many precede it once its parent is reached. A path turning right only at $2i-1$ gives $a_i$.

If two tuples of paths first differ at split $k$, their positive distance $D$ satisfies
\begin{equation}\label{eq:forestgap}
       |D-d_k|\le \sum_{l>k}d_l\le \tfrac43\rho_k d_k\le d_k/3 .
\end{equation}
This proves injectivity, with the right choice giving the larger value. The path map is continuous by uniform convergence and each path can be varied arbitrarily late. At most $(k+1)^m$ intervals of length $d_k/3$ cover the sum after $k$ splits. Thus the sum and each factor are compact, perfect and null. The all-left paths give zero.

\subsection{Two choices of separation}

We use an integer $M\ge2$ and probabilities $\pi =1/(M+1)$, $q=1-\pi $. The maximum displacement in grid steps will be $L=2M+1$. Suppose $X_0,Y_0\subset\Z$ describe the available positions of the left and right children. At an integer $z$ we test each child independently with probability $\pi $. The probability of detecting an unavailable position is
\[
 H(z)=\pi (\mathbf1_{X_0^c}(z)+\mathbf1_{Y_0^c}(z))
            -\pi ^2\mathbf1_{X_0^c\cap Y_0^c}(z).
\]
On a run $J$ of consecutive integers, suppose no $s\in X_0\cap J$ and $t\in Y_0\cap J$ have $t-s\in\{M,M+1\}$. We write $X=X_0\cap J$ and $Y=Y_0\cap J$. If $X$ has $r$ runs, $X+\{M,M+1\}$ has size $|X|+r$ and misses $Y$. Moreover, a point of $X\cap Y$ must lie among the first $M$ points of its run of $X$, or it belongs to $X+M$. Consequently
\[
           |X|+|Y|+|X\cap Y|/M\le |J|+M+1 .
\]
As $\pi /q=1/M$, summing the probabilities gives
\begin{equation}\label{eq:run}
 \sum_{z\in J}H(z)
 =\pi |J|+\pi q\left(|J|-|X|-|Y|-|X\cap Y|/M\right)
 \ \ge\ \pi |J|-\pi M .
\end{equation}

We recover the loss $\pi M$ by allowing the left child to move up to $M$ steps before placing the right child.

\begin{lemma}\label{lem:overlap}
Let $A,D\subset\Z$ be finite and disjoint. Suppose that for each $n\in A\cup D$ there is no pair as above in $[n,n+L]_{\Z}$. With
\[
 W=(A\cup D)+[0,M]_{\Z}, \qquad U=A+[0,M]_{\Z},
\]
every function $h$ satisfying $h\ge H$ on $W$ and $h=1$ on $U$ satisfies
$\sum_{z\in W}h(z)\ge |A|+\pi |D|$.
\end{lemma}
\begin{proof}
For any $s\in W$ some $n\in A\cup D$ satisfies $n\le s\le n+M$. Thus both possible right positions lie in $[n,n+L]_{\Z}$. In a run $J$ of $W$ let $c$ count the runs of $U$ there. Applying \eqref{eq:run} on the at most $c+1$ runs of $J\setminus U$ gives
\[
 \sum_{z\in J}h(z)\ge \pi |J|+q|J\cap U|-\pi M(c+1).
\]
Each run contains $M$ extra sites after its last generating point. Therefore $|J|\ge |J\cap(A\cup D)|+M$ and $|J\cap U|\ge|J\cap A|+cM$. Since $q\ge \pi $, summing gives the assertion.
\end{proof}

\subsection{A finite product of trees}

The finite construction begins with one vertex in each of $m$ trees. At step $k$ either one vertex splits or the trees remain unchanged. For a fixed mesh $s_k>0$ the available moves of a tuple at position $x$ depend on whether it contains the splitting vertex.
\begin{itemize}
\item An unaffected tuple may move to $x+i s_k$ for $i\in[0,L]_{\Z}$.
\item If one of its vertices splits, the two child tuples may occupy $x+i s_k,x+i's_k$ with $0\le i<i'\le L$ and $i'-i\in\{M,M+1\}$.
\end{itemize}
Different tuples may choose their moves independently, even if they share the splitting vertex. Given a measurable set $G$, a tuple \emph{fails} at $x$ if no choices put all its terminal descendants in $G$.

\begin{lemma}\label{lem:product}
If the initial tuple fails throughout a bounded interval $Q$, then
\[
       \left|\left(Q+[0,L\textstyle\sum_k s_k]\right)\setminus G\right|
                    \ge \pi ^m |Q| .
\]
\end{lemma}
\begin{proof}
Because a single vertex may belong to many tuples, we select vertices independently with probability $\pi $ and use the same selection for all tuples. Let $P(x)$ be the probability that some failed tuple at $x$ consists entirely of selected vertices. All failure sets are measurable by finite recursion. For one step with mesh $s=s_k$, we claim that for every bounded interval $I$,
\begin{equation}\label{eq:integral}
       \int_I P_{\rm before}(x)\,dx
        \le\int_{I+[0,Ls]}P_{\rm after}(x)\,dx .
\end{equation}
At a step without a split, failure persists at the same position since zero displacement is allowed. When a vertex $v$ splits, we condition on the selections of all unchanged vertices and keep them fixed on both sides of \eqref{eq:integral}.

On a lattice $x_0+s\Z$ we identify positions with their indices. Among positions in $I$ let $A$ consist of the indices where some selected unaffected tuple fails before the split. Let $D$ consist of the remaining indices where selecting $v$ produces a failed selected tuple. The conditional probabilities before the split sum to $|A|+\pi |D|$.

After the split let $X_0$ consist of the indices where all selected unaffected tuples succeed and all tuples using the left child and otherwise selected vertices succeed. The right child gives $Y_0$ in the same way. The conditional failure probability $h$ is one wherever a selected unaffected tuple fails, and equals $H$ elsewhere. For $n\in A$ an unaffected tuple fails throughout $[n,n+L]_{\Z}$ after the split, since it could move to any of those positions. For $n\in D$, a permitted pair from $X_0,Y_0$ in that interval would place both children of a failed tuple. Thus Lemma~\ref{lem:overlap} applies. Its sum lies inside $I+[0,Ls]$. Integrating over $0\le x_0<s$ and then averaging over the unchanged selections gives \eqref{eq:integral}.

Iteration starting at $Q$ proves the lemma, since the initial probability on $Q$ is $\pi ^m$ and the terminal probability is at most $\mathbf1_{\R\setminus G}$.
\end{proof}
\subsection{The limiting placement}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:forest}]
For integers $M_1>100/\eps$ and $M_{j+1}=2M_j$ we set $\pi _j=1/(M_j+1)$ and $\eta_j=\pi _j^m/8$. Since $\rho_k\to0$, there is a cut $k_0$ with $\rho_k<\eta_1/(8M_1)$ for every $k\ge k_0$. A tuple with partial value $z$ at this cut receives the interval starting at $1/4+z$ of length $h_{k_0}=d_{k_0}/M_1$. These intervals lie in $[0,1]$, so the density argument of Section~\ref{sec:limit} gives a normalized compact target $F\subset[0,1]$ with $1-|F|<\eta_1h_{k_0}$.

At the start of stage $j$, after split $b=k_{j-1}$, each tuple has an interval $Q$ of length $h_b\ge d_b/M_j$ with $|Q\setminus F|<\eta_j h_b$, and $\rho_k<\eta_j/(8M_j)$ for all $k\ge b$. For a trial end $l>b$ let $M=M_j$ and take $s_k=h_k=d_k/M$ for $b<k\le l$. The total movement of any tuple is bounded by
\[
       (2M+1)\sum_{b<k\le l}s_k\le4d_{b+1}<\eta_j h_b/2 .
\]
A terminal position must leave room inside $Q$ for the next stage. The permitted positions form the set
\[
 G_Q=\{y:[y,y+h_l]\subset Q,\quad |[y,y+h_l]\setminus F|<\eta_{j+1}h_l\}.
\]
For $h>0$, integration in the opposite order gives
\[
 \int_F |[y,y+h]\setminus F|\,dy\le h|F_h\setminus F|
\]
where $F_h$ is the closed $h$-neighborhood of $F$. Hence the measure of points of $F$ failing the density test is at most $|F_{h_l}\setminus F|/\eta_{j+1}\to0$. We can therefore choose $l=k_j$ so large that both this bound and $h_l$ are below $\eta_j h_b$, and that $\rho_k<\eta_{j+1}/(8M_{j+1})$ for all $k\ge l$. Counting also the right edge and $Q\setminus F$ gives $|Q\setminus G_Q|<3\eta_j h_b$.

We apply Lemma~\ref{lem:product} to the subtrees of each entry tuple, leaving them unchanged at splits elsewhere. The enlarged interval misses $G_Q$ in length less than $4\eta_j h_b<\pi _j^m h_b$, so a start in $Q$ succeeds. Since each descendant tuple comes from a unique tuple at the start of the block, its terminal position $y$ determines an unambiguous interval $[y,y+h_l]$ for the next stage. The nested intervals meet $F$ and shrink to a point of $F$, defining a map $g$ on the sum.

For $x<y$ first separated at split $k$ of stage $j$ ending at $l$, the initial image separation is $d_k$ or $d_k+h_k$. Later movements in the stage lie in $[0,4d_{k+1}]$ and the final intervals have length $h_l$. Thus
\[
       |g(y)-g(x)-d_k|\le h_k+4d_{k+1}+h_l\le 3d_k/M_j .
\]
By \eqref{eq:forestgap}, $y-x$ differs from $d_k$ by at most $d_k/M_j$ and is at least $2d_k/3$. The secant slope therefore differs from one by at most $6/M_j$. For $k\le k_0$ we use $|g(x)-1/4-x|\le h_{k_0}+\sum_{l>k_0}d_l\le2d_{k_0}/M_1$ to get the bound $6/M_1$. The slopes tend uniformly to one at small distances by \eqref{eq:forestgap}. Lemma~\ref{lem:extension} gives the required diffeomorphism with derivative within $9/M_1$ of one before undoing the target normalization.
\end{proof}
\section{How fast can the derivative approach its limiting values?}\label{sec:rates}

The block ends in both proofs depend on the target. The resulting derivatives are continuous, but their rates of continuity can be arbitrarily slow. We now determine exactly which families of bounds on these rates suffice.

For an increasing $C^1$ diffeomorphism $f$ of $\R$, let $r_f(n)$ be the least positive integer $k$ for which
\[
  x,y\in[0,1],\quad |x-y|\le 2^{-k}
                 \quad\Longrightarrow\quad |f'(x)-f'(y)|\le 2^{-n}.
\]
Uniform continuity gives existence and $r_f$ is nondecreasing. For functions on the positive integers we write $h\le^*g$ if $h(n)\le g(n)$ for all sufficiently large $n$. A family $\cR\subset\N^\N$ is \emph{dominating} if every $h\in\N^\N$ satisfies $h\le^*g$ for some $g\in\cR$. We write $\mathcal F_{\cR}$ for the increasing $C^1$ diffeomorphisms with $r_f\le^*g$ for some $g\in\cR$.

\begin{theorem}\label{thm:rates}
Let $S\subset[0,1]$ be nonempty, compact and perfect. Suppose that every measurable set of positive measure contains $f(S)$ for some increasing $C^1$ diffeomorphism of $\R$. The same assertion holds with $f\in\mathcal F_{\cR}$ if and only if $\cR$ is dominating.

In fact, if $\cR$ is not dominating, then for every nonempty compact perfect $P\subset[0,1]$ there is a null $G_\delta$ set $B$ such that $P\cap f^{-1}(B)$ is dense in $P$ for every $f\in\mathcal F_{\cR}$.
\end{theorem}

This applies to the sums of Theorem~\ref{thm:forest} and to every nontrivial sum of Theorem~\ref{thm:main} after an affine normalization into $[0,1]$. The least size of a sufficient family is the dominating number $\mathfrak d$, the least cardinality of a dominating family. No countable list $(g_i)$ suffices, as witnessed by $h(n)=1+\max_{i\le n}g_i(n)$. The single bound $g(n)=n^2$ already allows every positive H\"older exponent and every finite H\"older constant for $f'$.

We adapt the tree and random shifts of Yavicoli \cite[Lemmas~3.1 and 3.2]{Y}. As in her proof of Lemma~3.2, for a given measure bound we fix the allowable oscillation of the derivative \emph{before} choosing the length of the interval on which to test it. This lets us treat even uncountable families that fail to dominate.

\subsection{One parameter along a path}

Each internal vertex $v$ of a binary tree of depth $n$ receives an independent uniform mark $R_v$ in $\T=\R/\Z$, represented in $[0,1)$. For $t\in J=[1/2,3/4]$ we allow a left turn when $R_v\in[0,1-t]$ and a right turn when $R_v\in[0,t]$.

\begin{lemma}\label{lem:marks}
For every $\gamma>0$ there are $n$ and $\delta>0$ such that the probability of a path to depth $n$ allowed for a single $t\in J$ throughout is less than $\gamma$, even after enlarging each test interval by the closed $\delta$-neighborhood on $\T$.
\end{lemma}
\begin{proof}
This also follows from Yavicoli \cite[Lemma~2.1, (7)]{Y}.
Dividing her marks and slopes by two gives our tests with tolerance $1/(2n)$ and a bound tending to zero. For a direct qualitative argument, first consider the exact tests. For a closed interval $I=[a,b]\subset J$ let $q_n(I)$ be the probability of a path whose turns are all allowed at some common parameter in $I$, with $q_n(\varnothing)=0$. The events are measurable, since for each path the constraints on the marks and parameter form a compact set whose projection is compact. Truncation gives a decreasing limit $q(I)$.

Conditional on root mark $r$, the two subtrees use parameter intervals $I_L=I\cap(-\infty,1-r]$ and $I_R=I\cap[r,\infty)$. Independence gives
\[
 q_{n+1}(I)=\int_0^1\big(q_n(I_L)+q_n(I_R)-q_n(I_L)q_n(I_R)\big)\,dr .
\]
For $r\le1/4$ both intervals equal $I$. The integral of the first two terms equals
\[
 (1-w)q_n(I)+\int_a^b\big(q_n([a,s])+q_n([s,b])\big)\,ds,\qquad w=b-a,
\]
since the left interval is full up to $1-b$ and the right one up to $a$. Bounded convergence yields
\[
 wq(I)+q(I)^2/4\le\int_a^b\big(q([a,s])+q([s,b])\big)\,ds .
\]
By monotonicity the integral is at most $2wq(I)$. Hence $q(I)\le4w$ even for a singleton. Let $D=\sup_{w>0}q(I)/w$. The lengths of the two subintervals add to $w$, so the same integral is at most $Dw^2$. Dividing by $w^2$ and taking the supremum gives $D+D^2/4\le D$. Thus $D=0$.

We may now fix $n$ with $q_n(J)<\gamma$. As $\delta$ decreases to zero the enlarged events decrease to the exact event, by finiteness of the paths and compactness of $J$. This gives the required $\delta$.
\end{proof}

\begin{lemma}\label{lem:hit}
For every $T\ge2$ and $\xi>0$ there exists $\tau>0$ with the following property. For every nonempty compact perfect $P\subset[0,1]$ and every open interval $U$ meeting $P$, some open set $H$ of measure less than $\xi$ meets $f(P\cap U)$ for every $C^1$ map satisfying
\[
       |f|\le T,\quad 1/T\le f'\le T\ \text{ on }[0,1],
                  \qquad \osc_{U\cap[0,1]} f'\le\tau .
\]
\end{lemma}
\begin{proof}
A finite set $\mathcal C$ of positive numbers suffices for the interiors of $cJ$, $c\in\mathcal C$, to cover $[1/T,T]$. For $\gamma=\xi/(4T\#\mathcal C)$, Lemma~\ref{lem:marks} gives $n$ and $\delta$. Thus we can fix $\eta\in(0,1/4)$ and $\tau>0$ with $\tau+T\eta<\delta\min\mathcal C$ independently of $P$ and $U$.

We build a tree of depth $n$ whose root is $P\cap U$. In the relatively open piece at vertex $v$ we choose two points $a_v<b_v$, writing $d_v=b_v-a_v$. The two children are the intersections of this piece with open neighborhoods of radius $\eta d_v$ about the respective points. Perfectness ensures that the construction continues. Each leaf has a chosen point.

For fixed $c$ and independent uniform shifts $s_v\in\T$, our marks at $y$ are
\[
             R_v(y)=y/(cd_v)+s_v\pmod1,\qquad -T\le y\le T .
\]
For each $y$ the marks have the distribution of Lemma~\ref{lem:marks}. The set of $y$ admitting a path for the enlarged tests with a common parameter is compact, by projection as before. Its expected length is at most $2T\gamma$ by integration. Since $2T\gamma<\xi/\#\mathcal C$, there exist shifts for which this compact set lies in an open set of length less than $\xi/\#\mathcal C$. The union of these open sets over $c$ gives $H$.

Given $f$, we choose $x\in P\cap U$ and $c$ with $t=f'(x)/c\in J$. At vertex $v$ we go left if the representative $r$ of $R_v(f(a_v))$ lies in $[0,1-t]$. Otherwise we go right, since $r+t$ modulo one lies in $[0,t]$. For the eventual leaf point $z$, a left turn gives circle distance at most $T\eta/c$ from $R_v(f(z))$ to $r$. On a right turn, the mean value theorem gives
\[
 \left|\frac{f(z)-f(a_v)}{cd_v}-t\right|
       \le \frac{|f(z)-f(b_v)|}{cd_v}
            +\frac1c\left|\frac{f(b_v)-f(a_v)}{d_v}-f'(x)\right|
       \le (T\eta+\tau)/c .
\]
Both errors are below $\delta$. Thus $f(z)$ passes every enlarged test and belongs to $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
A dominating family allows every increasing $C^1$ diffeomorphism. Otherwise we fix $h\in\N^\N$ such that $h(n)>g(n)$ infinitely often for each $g\in\cR$. We enumerate the open intervals with rational endpoints meeting $P$ as $U_1,U_2,\ldots$.

For $j\ge2$ we obtain $\tau_j$ from Lemma~\ref{lem:hit} with $T=j$ and $\xi=2^{-j}/j$. We choose strictly increasing positive integers $n_j$ with $2^{-n_j}\le\tau_j$ and set
\[
                b_j=\max_{n_j\le n<n_{j+1}} h(n).
\]
For every $i\le j$ we choose an open interval $V_{ji}\subset U_i$ meeting $P$ of length at most $2^{-b_j}$. Let $H_j$ be the union of the open sets supplied by the lemma for these $j$ intervals. Then $|H_j|<2^{-j}$.

For $f\in\mathcal F_{\cR}$ there exists $g\in\cR$ with $r_f\le^*g$. Infinitely many blocks contain an $n$ for which
\[
           r_f(n_j)\le r_f(n)\le g(n)<h(n)\le b_j .
\]
In such a block the oscillation on each $V_{ji}\cap[0,1]$ is at most $2^{-n_j}$. For all large $j$ the other bounds hold by compactness and positivity of $f'$. Thus infinitely often $H_j$ meets every $f(P\cap U_i)$ with $i\le j$.

Let $B=\bigcap_{N\ge2}\bigcup_{j\ge N}H_j$. The tail sums show that $B$ is null. The preimage of every open tail union is relatively open and dense on $P$. Their intersection is dense by the Baire category theorem. In particular, taking $P=S$, the full-measure complement of $B$ contains no allowed image of $S$.
\end{proof}

Replacing $B$ by $B\cup(-B)$ also excludes decreasing maps subject to the same modulus bounds, by applying the theorem to $-f$.

\subsection{A question on repeated summands}

The bound in Lemma~\ref{blocklemma} involves a sum of reciprocal subdivision counts, whereas Lemma~\ref{lem:product} has no such term. This leaves a question about the set $C_0$ of Proposition~\ref{prop:tree}. If $0<r_{j+1}\le r_j/2$ and $r_{j+1}/r_j\to0$, does every finite real linear combination of copies of $C_0$ satisfy \eqref{eq:goal} for all positive-measure targets and all $0<\eps<1$? A particular case is $C_0-C_0$ with $r_{j+1}/r_j=1/(j+4)$. Theorem~\ref{thm:forest} treats $C_0$ itself at these scales after normalization, but in the difference set the two summands can split at the same vertex.

\end{document}